\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Random translations of the critical beta-splitting leaf profile},
  pdfauthor={Yiheng Fang}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Ncal}{\mathcal N}
\newcommand{\Ent}{\mathcal H}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\title{Random translations of the critical beta-splitting leaf profile}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(P_n(k)\) be the fraction of leaves at depth \(k\) in a critical
beta-splitting tree and let \(M_n\) be their average depth. We prove
that a single random translation describes the leading fluctuations of
the whole profile. Translating \(\E P_n\) by \(M_n-\E M_n\), rounded
to the nearest integer, gives an expected supremum error of
\(o((\log n)^{-2})\). The first-order correction is proportional to
\(x\phi(x)\) at standardized depth \(x\), where \(\phi\) is the
standard normal density. Under a common fragmentation coupling,
\((M_n-\E M_n)/\log n\) converges in \(L^1\) to a nondegenerate
entropy martingale limit. We also obtain uniform local limits for
the depth of a uniform leaf and the first lattice difference of its
mass function. The proof uses the jump times of a tagged fragment
to control the characteristic function on the full lattice interval
and compares mean profiles for nested samples at a deterministic
fragmentation time.
\end{abstract}



\section{Introduction}

A random tree determines a probability distribution on the integers
by assigning equal mass to the depth of each leaf. Averaging this
distribution over trees gives the law of the depth of a uniform leaf.
In the critical beta-splitting model this law is asymptotically Gaussian
on the scale \((\log n)^{3/2}\) \cite{AP}. How much does the depth
distribution vary from tree to tree? We show that its leading
fluctuations are determined at every lattice point simultaneously by
the average depth within the tree. The latter fluctuates on the
smaller scale \(\log n\).

\subsection{Model and results}
Write \(H_j=\sum_{i=1}^j i^{-1}\), with \(H_0=0\). A block of \(m\ge2\)
leaves splits into two ordered blocks of sizes \(i\) and \(m-i\) with
probability
\begin{equation}\label{eq:split}
  \frac{m}{2H_{m-1}i(m-i)},\qquad 1\le i<m.
\end{equation}
The two blocks evolve independently by the same rule until all blocks
are singletons. Depth counts edges from the root. Let \(P_n(k)\) be the
fraction of leaves at depth \(k\) in the resulting tree, extended by zero
to negative integers. If \(D_n\) is the depth of a uniformly chosen leaf,
write
\[
 q_n(k)=\E P_n(k)=\Prob(D_n=k),\qquad
 M_n=\sum_{k\in\Z}kP_n(k),\qquad
 \mu_n=\E M_n=\E D_n.
\]
Thus \(D_1=M_1=\mu_1=0\). All logarithms are natural. For \(n\ge2\) put
\begin{equation}\label{eq:scales}
 a=\zeta(2),\quad b=2\zeta(3),\quad L=\log n,\quad
 s=s_n=\left(\frac{bL^3}{3a^3}\right)^{1/2},\quad
 x_k=x_{n,k}=\frac{k-\mu_n}{s}.
\end{equation}
We use \(\phi(x)=(2\pi)^{-1/2}e^{-x^2/2}\) and
\(g(x)=x\phi(x)=-\phi'(x)\). Unless otherwise indicated, suprema over
depths are over \(\Z\).

\begin{theorem}[Uniform profile fluctuations]\label{thm:main}
All the trees can be coupled to a homogeneous binary fragmentation of
unit mass with ordered dislocation measure
\(\mathrm{d}u/[2u(1-u)]\), \(0<u<1\). If its masses at time \(t\) are
\(p_j(t)\), then the martingale
\begin{equation}\label{eq:entropy}
 Z_t=t+\frac{1}{a}\sum_j p_j(t)\log p_j(t)
\end{equation}
converges almost surely and in \(L^2\) to a nonconstant random variable
\(Z\). In this coupling,
\begin{align}
 Y_n&:=\frac{M_n-\mu_n}{L}\ \longrightarrow\ Z
       \quad\text{in }L^1, \label{eq:mean}\\
 \E\sup_k\left|
    \frac{s^2}{L}\bigl(P_n(k)-q_n(k)\bigr)-Y_n g(x_k)
          \right|&\longrightarrow 0. \label{eq:profile}
\end{align}
In particular, if \(R_n\) denotes the supremum in \eqref{eq:profile}
restricted to \(k\ge0\), then \((R_n,Y_n)\) converges jointly in
distribution to \((0,Z)\).
\end{theorem}

The factor \(g\) is negative to the left of the center and positive
to its right, as one would expect when translating a bell-shaped
profile to greater depths. Indeed, a shift \(h=O(L)\) of the Gaussian
approximation changes it by
\[
 \frac{1}{s}\left[\phi\left(x_k-\frac{h}{s}\right)-\phi(x_k)\right]
 =\frac{h}{s^2}g(x_k)+O(h^2/s^3)
\]
uniformly in \(k\). This explains the order \(L/s^2\) of the random
correction. The next theorem permits the same interpretation for the
actual mean profile.

\begin{theorem}[Annealed local limits]\label{thm:local}
As \(n\to\infty\),
\begin{align}
 \sup_k\left|s q_n(k)-\phi(x_k)\right|&\longrightarrow0,
       \label{eq:local}\\
 \sup_k\left|s^2\bigl(q_n(k+1)-q_n(k)\bigr)+g(x_k)\right|
       &\longrightarrow0. \label{eq:deriv}
\end{align}
\end{theorem}

\begin{corollary}[Integer translation]\label{cor:shift}
Let \(B_n\) be a nearest integer to \(M_n-\mu_n\), with any fixed
convention for ties. Then
\[
 \E\sup_k |P_n(k)-q_n(k-B_n)|=o(L^{-2}).
\]
\end{corollary}

\begin{proof}
Let \(\epsilon_n\) be the left side of \eqref{eq:deriv} and let
\(\omega_g\) be the modulus of continuity of \(g\). Summing first
differences in either direction gives, for every integer \(j\),
\[
 \sup_k\left|\frac{s^2}{L}\bigl(q_n(k-j)-q_n(k)\bigr)
             -\frac{j}{L}g(x_k)\right|
 \le \frac{|j|}{L}\left(\epsilon_n+\omega_g(|j|/s)\right).
\]
By \eqref{eq:mean}, \(B_n/L\to Z\) in \(L^1\), so \(|B_n|/L\) is
uniformly integrable and \(B_n/s\to0\) in probability. Since
\(\omega_g\) is bounded and tends to zero at zero, the right side for
\(j=B_n\) tends to zero in mean. Now use \eqref{eq:profile},
\(|B_n/L-Y_n|\le 1/(2L)\) and \(s^2/L=bL^2/(3a^3)\).
\end{proof}

\subsection{Relation to previous work}
Aldous and Pittel \cite{AP} obtained moment asymptotics and central
limit theorems for the graph depth and continuous-time height of a
uniform leaf. Aldous and Janson \cite{AJ} developed the exchangeable
fragmentation representation of the tree. The size of the block
containing a tagged leaf, observed at its successive splits, is the
harmonic descent chain. Iksanov \cite{Iksanov} related this chain to
regenerative compositions. Iksanov, Nikitin and Yakymiv \cite{INY}
used the corresponding occupancy scheme to prove joint central limit
theorems for tagged heights. Poissonized counts of occupied gaps of
subordinators were studied by Barbour and Gnedin \cite{BG}.

The Sackin index is \(nM_n\). Its fluctuations form part of the
balance-index problem posed in \cite[Open Problem 10]{AJoverview}.
Schubr \cite[Remark 1.6]{Schubr} credits Z.~He with identifying
the entropy martingale limit for the Colless index and observing the
same limit for the Sackin index. Independently, Shmalo
\cite[Theorem 1.2]{Shmalo} proved convergence of both centered indices
on the scale \(n\log n\) to a common non-Gaussian law, with convergence
of all moments. In particular, uniqueness of the distributional limit
in \eqref{eq:mean} identifies the law of \(Z\) with this law. Schubr
\cite[Theorem 8.1]{SchubrVar} also reports a martingale limit for the
within-tree variance of leaf depth. Our main result concerns the entire
profile. We derive the convergence of its mean in the same coupling
that gives the uniform approximation \eqref{eq:profile}.

For binary search trees and several families of recursive trees,
Kabluchko, Marynych and Sulzbach \cite{KMS} obtained random corrections
to Gaussian profiles through Edgeworth expansions for one-split
branching random walks. Here the width of the profile is of order
\(L^{3/2}\). The error bound \(o(1/s)\) in \eqref{eq:local} alone
falls short of the precision \(o(L/s^2)\) needed in \eqref{eq:profile}.
We compare two nearby sample sizes directly. This lets us apply the
Gaussian approximation to a difference of characteristic functions
in which the leading common term has already canceled.

\subsection{Plan of proof}
At time \(T=8\log L\) the fragmentation partitions the sample into
blocks. A block containing \(m\) labels at depth \(d\) contributes a
mean profile \(q_m(k-d)\) with weight \(m/n\). The displacement of
this profile from \(q_n\) is approximately
\[
 d+\frac{L}{a}\log(m/n).
\]
The two parts of the displacement have different origins. In units of
\(L\), the sample average of \(d\) is \(T+o_{L^1}(1)\), while the
sample average of \(a^{-1}\log(m/n)\) is minus the fragmentation
entropy divided by \(a\), up to \(o_{L^1}(1)\). Their sum approximates
\(Z_T\) even though each term grows in absolute value. The expected
sum of squared sample weights is at most \(n^{-1}+e^{-T}\). Conditional
independence thus gives an expected supremum error of order at most
\(n^{-1/2}+L^{-4}\) when we replace descendant profiles by their means.

The key estimate compares \(q_m(k-d)\) with \(q_n(k)\) uniformly
over the sizes and depths carrying most of the sample mass. After
constructing the fragmentation in Section~\ref{sec:frag}, we couple
the two tagged depths by counting occupied gaps of one subordinator
in Section~\ref{sec:depth}. The coupling controls the difference of
the characteristic functions near zero. In Section~\ref{sec:decay}
we obtain decay away from zero by neglecting the effect of very
small jumps on the tagged mass while still counting their occupied
gaps. This produces a conditional Poisson count whose mean depends
on the times of the larger jumps. Averaging over those times gives
the cancellation needed at intermediate frequencies.
Section~\ref{sec:invert} proves Theorem~\ref{thm:local} and the
uniform comparison by Fourier inversion. Section~\ref{sec:cut}
completes the proof at the cut.

Throughout, \(c,C\) denote positive constants whose values may change.
We write \(\norm{X}_2=(\E|X|^2)^{1/2}\) for random variables.

\section{Sampling a common fragmentation}\label{sec:frag}

We describe a realization of the fragmentation in \cite{AJ} that keeps
track of all sample sizes and of the jumps along one route.

\subsection{Lines of descent and visible splits}
Start with one line of mass one. Each line carries an independent
Poisson random measure of ages and fractions with intensity
\[
 \dd t\,\nu(\mathrm{d}w),\qquad
 \nu(\mathrm{d}w)=\frac{\mathrm{d}w}{w(1-w)},\qquad 0<w<1/2.
\]
At a point of this measure the line retains fraction \(1-w\) of its
mass immediately before the point. A new line receives fraction \(w\).
An independent fair coin orders the children, giving the ordered
intensity in Theorem~\ref{thm:main}. The product of retained fractions
is positive on every compact age interval because
\(\int -\log(1-w)\,\nu(\mathrm{d}w)<\infty\). One may assign independent
offspring measures recursively over finite generations by enumerating
points in a countable partition into sets of finite intensity.

Conditionally on the fragmentation, route countably many labels
independently from the initial line. At each point a label on that line
moves to the new line with probability \(w\), using independent choices.
For a single label the switches occur at rate
\(\int w\,\nu(\mathrm{d}w)=\log 2\) by thinning and restarting on a
fresh line. Almost surely in the construction, almost every route has
only finitely many switches on each compact interval. The conditional
probability of occupying a given line at any time is the product of
the fractions along its ancestry, hence its mass. This proves mass
conservation at all times. We use the history revealing points,
orientations and label choices up to the time in question. The auxiliary
enumeration of offspring is kept out of this history. At a deterministic
cut the living lines have independent futures, scaled by their current
masses, by independent increments of their Poisson measures and
independence of the offspring measures.

For the first \(n\) labels, retain just the splits at which both children
receive labels from the block being split. Call these splits visible.
For \(m\) labels together the rate of a visible split with \(i\) on the
left is
\[
 \binom mi\int_0^1 u^i(1-u)^{m-i}\frac{\dd u}{2u(1-u)}
 =\frac{m}{2i(m-i)},\qquad 1\le i<m.
\]
These rates sum to \(H_{m-1}\). Points at which all \(m\) labels switch
to the new line form a disjoint thinning of finite rate
\(\int w^m\,\nu(\mathrm{d}w)\). At such a switch the same clocks restart
independently, preserving the exponential law and type probabilities of
the next visible split. After a visible split the two futures are
independent by the Poisson restart property. This proves
\eqref{eq:split} and couples all sample sizes. By exchangeability we
may and do take \(D_m\) to be the depth of label 1 in the first \(m\)
labels. At a visible split the probability that its block loses \(j\)
labels is \(1/(jH_{m-1})\), by size biasing \eqref{eq:split}.

\subsection{The tagged mass}
Let \(S_t\) be minus the logarithm of the mass containing label 1 at
time \(t\). On this route the lost fractions \(v\) form a Poisson random
measure \(\Ncal\) of intensity \(\dd t\,\mathrm{d}v/v\) on
\((0,\infty)\times(0,1)\). Indeed, continuing on a line gives
\(v=w\) with intensity in the fraction variable \((1-w)\nu(\mathrm{d}w)\),
whereas switching gives \(v=1-w\) with intensity \(w\nu(\mathrm{d}w)\).
Given the switch times and fractions, the continuing points concatenate
independent restrictions of a common Poisson law by independent thinning.
Thus, with \(\ell(v)=-\log(1-v)\),
\[
 S_t=\sum_{(r,v)\in\Ncal\,:\,r\le t}\ell(v).
\]
For every integer \(j\ge1\), a change of variables and geometric
expansion give
\begin{equation}\label{eq:mom}
 \int_0^1\ell(v)^j\frac{\dd v}{v}
 =\int_0^\infty\frac{x^j}{e^x-1}\dd x=j!\,\zeta(j+1).
\end{equation}
In particular \(\E S_t=at\), \(\Var S_t=bt\). The Poisson exponential
formula gives
\begin{equation}\label{eq:exp}
 \E e^{-S_t}=e^{-t},\qquad
 \E e^{S_t/2}=e^{\kappa t},\qquad
 \kappa=\int_0^1\frac{(1-v)^{-1/2}-1}{v}\dd v=2\log 2,
\end{equation}
where the last integral uses the substitution \(\sqrt{1-v}\).

\begin{lemma}\label{lem:mart}
The process in \eqref{eq:entropy} is a right-continuous martingale
with a nonconstant almost sure and \(L^2\) limit \(Z\). Moreover,
\begin{equation}\label{eq:mtail}
 \E|Z-Z_t|^2=e^{-t}\E Z^2,\qquad t\ge0.
\end{equation}
\end{lemma}

\begin{proof}
The entropy \(\Ent_t=-\sum_j p_j(t)\log p_j(t)\) is the conditional
mean of \(S_t\) given the fragmentation. Consequently
\[
 \E\Ent_t=at,\qquad \Var\Ent_t\le bt,\qquad
 \E\sum_j p_j(t)^2=\E e^{-S_t}=e^{-t}.
\]
Averaging the nonnegative jumps along a route and using Tonelli's
theorem gives
\begin{equation}\label{eq:jumps}
 \Ent_t=\sum_{r\le t}p_{\mathrm{par}}(r-)
   \bigl[-w_r\log w_r-(1-w_r)\log(1-w_r)\bigr].
\end{equation}
Here the sum runs over dislocations on all lines and the mass
\(p_{\mathrm{par}}(r-)\) of the splitting line is the conditional probability
of reaching it just before the split. Finiteness at integer times makes
this jump sum right-continuous on every compact interval.

Expanding the logarithms of descendant masses gives, conditionally on
the history at \(t\),
\[
 \Ent_{t+h}-\Ent_t=\sum_j p_j(t)\Ent_h^{(j)},
\]
where the \(\Ent_h^{(j)}\) are independent copies of \(\Ent_h\)
independent of this history. By Jensen's inequality, the conditional
second moment of a tail of the series is at most \(\E\Ent_h^2\)
times the square of the remaining mass. This proves \(L^2\)
convergence. It follows that \(Z_t=t-\Ent_t/a\) is a martingale and
\[
 \E(Z_{t+h}-Z_t)^2
 =\E\sum_j p_j(t)^2\,\frac{\Var(\Ent_h)}{a^2}
 =e^{-t}\E Z_h^2 .
\]
Since \(\E Z_h^2\le bh/a^2\), summing over orthogonal unit increments
and a final interval of length less than one proves \(L^2\)-boundedness.
The martingale convergence theorem gives almost sure and \(L^2\)
convergence. Letting \(h\to\infty\) in the last display gives
\eqref{eq:mtail}. If the limit were
constant, the martingale would vanish at every rational time almost
surely and hence everywhere by right continuity. This would give
\(\Ent_t=at\), contradicting \eqref{eq:jumps} since the initial line
has positive probability of a split with \(w>1/4\) before time one.
\end{proof}

\section{Tagged depths in nested samples}\label{sec:depth}

\subsection{Occupied gaps and compensation}
Given the fragmentation and the tagged route, the first point at which
another label leaves this route is \((t,v)\in\Ncal\) with probability
\[
 W_{t,v}=e^{-S_{t-}}v.
\]
These weights sum to one. Indeed, they are the downward jumps of
\(e^{-S_t}\), whose total decrease on any compact interval is the sum
of its jumps by truncation of the summable log losses. Its limit at
infinity is zero by monotonicity and \eqref{eq:exp}. Since the weights
depend only on \(\Ncal\), the choices of the other labels remain
conditionally independent given \(\Ncal\) alone. Equivalently, one can
sample the gaps \((S_{t-},S_t)\) with independent unit exponential
observations. Let \(A_r\) count distinct points chosen in the first
\(r\) draws, with \(A_0=0\). There is one visible edge for each such
point, so that simultaneously for all \(m\),
\begin{equation}\label{eq:occupy}
 D_m=A_{m-1}.
\end{equation}

Take a rate-one Poisson process \(N\) independent of the construction
and the draws, and define \(K_y=A_{N(e^y)}\) for \(y\in\R\). Given
\(\Ncal\), arrivals at the different points are independent Poisson
processes of rates \(W_{t,v}\). Multiplying each first arrival time by
its rate produces independent unit exponential marks \(E_{t,v}\) whose
conditional law is independent of \(\Ncal\). We obtain
\begin{equation}\label{eq:tests}
 K_y=\sum_{(t,v)\in\Ncal}
   \ind\{E_{t,v}\le e^{y-S_{t-}}v\}.
\end{equation}
The same marks work for every \(y\). From now on, for compensation
in the route time \(t\), we use the filtration of this marked Poisson
measure. Its intensity in coordinates \((t,v,\xi)\) is
\(\dd t\,(\mathrm{d}v/v)e^{-\xi}\dd\xi\) for \(\xi>0\). The
threshold at a candidate fraction \(v\) uses only the past. Integrating
the indicator against this intensity gives the terminal compensator
\begin{equation}\label{eq:comp}
 I_y=\int_0^\infty F(y-S_t)\dd t,\qquad
 F(u)=\int_0^1(1-e^{-e^u v})\frac{\dd v}{v},\qquad
 F'(u)=1-e^{-e^u}.
\end{equation}
Replacing \(S_{t-}\) by \(S_t\) in the time integral has no effect.

The bounds \(F(u)\le e^u\) and \(1-F'(u)\le e^{-u}\) imply, for
\(c_0=\lim_{u\to\infty}(F(u)-u)\),
\begin{align}
 |F(u)-u_+|&\le C\min(1,e^u),\qquad u\in\R,\label{eq:F}\\
 |F(u)-u-c_0|&\le e^{-u},\qquad u\ge0.\label{eq:Flinear}
\end{align}
For \(y\ge0\), \eqref{eq:exp} gives
\begin{equation}\label{eq:min}
 \E\min(1,e^{y-S_t})\le\min(1,e^{y-t}).
\end{equation}
Since \(S_t\ge0\), \eqref{eq:F} and Minkowski's inequality yield
\[
 \norm{I_y}_2\le C(1+y)\int_0^\infty\min(1,e^{(y-t)/2})\dd t
 \le C(1+y)^2.
\]
Poisson compensation and the isometry for compensated integrals give
\begin{equation}\label{eq:iso}
 \E K_y=\E I_y,\qquad \norm{K_y-I_y}_2^2=\E I_y.
\end{equation}
For \(0\le z\le y\) put \(\delta=y-z\). The difference of the two
indicators in \eqref{eq:tests} is itself an indicator. Hence
\begin{equation}\label{eq:diffiso}
 \norm{(K_y-K_z)-(I_y-I_z)}_2^2
   =\E(I_y-I_z)\le\delta(1+y),
\end{equation}
using \(F'(u)\le\min(1,e^u)\) and \eqref{eq:min}. These isometries
follow first for simple predictable integrands by orthogonality of
compensated Poisson increments and then by \(L^2\) approximation.
The preceding bounds justify passage to the infinite time interval.

\begin{lemma}[Fixed sample sizes]\label{lem:fixed}
For every \(m\ge1\),
\begin{equation}\label{eq:fixed}
 \E|D_m-K_{\log m}|\le C\frac{(1+\log m)^2}{\sqrt m},
 \qquad \E D_m^2\le C(1+\log m)^4.
\end{equation}
\end{lemma}

\begin{proof}
On \(\{N(2m)\ge m\}\) we have \(A_m\le K_{\log(2m)}\). This event
is independent of \(A_m\) and has probability bounded below uniformly
in \(m\) by the Poisson tail bound. Thus \eqref{eq:iso} and the bound
on \(\norm{I_y}_2\) imply \(\norm{A_m}_2\le C(1+\log m)^2\).
This gives the second assertion by \eqref{eq:occupy}.

For \(f(r)=\E A_r\) the increments
\[
 f(r+1)-f(r)=\E\sum_{(t,v)\in\Ncal}W_{t,v}(1-W_{t,v})^r
\]
decrease in \(r\), so they are at most \(f(r)/r\) for \(r\ge1\).
Given \(N(m)=j\), monotonicity of the nested counts makes the mean
absolute discrepancy in \eqref{eq:fixed} equal to \(|f(j)-f(m-1)|\).
For \(m\ge4\) and \(j\ge m/2\), bound this by \(|j-m+1|\) times the
increment bound at \(\lfloor m/2\rfloor\), and use
\(\E|N(m)-m+1|\le1+\sqrt m\). The remaining event contributes at most
\(m\Prob(N(m)<m/2)\), exponentially small in \(m\). Enlarging the
constant covers the smaller sizes.
\end{proof}

\subsection{Comparison of nearby sizes}

\begin{lemma}\label{lem:near}
Uniformly over integers \(n/L^{64}\le m\le n\), as \(n\to\infty\),
\begin{equation}\label{eq:near}
 \E\left|D_m-D_n-\frac{L}{a}\log(m/n)\right|
 \le C\sqrt L\log L .
\end{equation}
\end{lemma}

\begin{proof}
We first compare the derivative of the integrand in \eqref{eq:comp}
with a deterministic step function. For \(r\ge0\),
\begin{equation}\label{eq:step}
 \E\int_0^\infty |F'(r-S_t)-\ind\{t<r/a\}|\dd t
       \le C\sqrt{1+r}.
\end{equation}
For \(t\le2(1+r)\) put \(h=|r-at|\). On \(|S_t-at|<h/2\) the error
is at most \(e^{-h/2}\) by \eqref{eq:comp}. The exceptional event has
probability at most \(\min(1,4bt/h^2)\) by Chebyshev's inequality,
with bound one at \(h=0\). Integrating in \(r-at\) and splitting at
\(h=\sqrt{1+r}\) gives \(O(\sqrt{1+r})\). For larger \(t\) the
indicator vanishes since \(a>1\), and \eqref{eq:min} bounds the
remaining integral by \(\int_{2(1+r)}^\infty e^{r-t}\dd t\).

Integrate \eqref{eq:step} over \(z\le r\le y\), where \(0\le z\le y\).
The step function contributes \((y\delta-\delta^2/2)/a\).
Together with \eqref{eq:diffiso} this yields
\[
 \E|K_y-K_z-y\delta/a|
 \le\sqrt{\delta(1+y)}+C\delta\sqrt{1+y}+\delta^2/(2a).
\]
Set \(y=L\) and \(z=\log m\). Since \(0\le\delta\le64\log L\),
the right side is \(O(\sqrt L\log L)\). By Lemma~\ref{lem:fixed},
the two replacements by fixed sample sizes together cost at most
\(C(1+L)^2 L^{32}/\sqrt n=o(1)\), uniformly in \(m\). This proves
\eqref{eq:near}.
\end{proof}

\subsection{Central frequencies}
Write \(\chi_n(\theta)=\E\exp\{\ii\theta(D_n-\mu_n)\}\).

\begin{lemma}\label{lem:central}
For \(u\in\R\) and \(n\) sufficiently large,
\begin{equation}\label{eq:central}
 |\chi_n(u/s)-e^{-u^2/2}|\le C(|u|+|u|^3)/\sqrt L .
\end{equation}
\end{lemma}

\begin{proof}
Let \(t_0=L/a\) and \(J=\int_0^{t_0}(L-S_t)\dd t\). We claim
\(\E|D_n-J|\le CL\). Indeed, Lemma~\ref{lem:fixed} and
\eqref{eq:iso} allow replacement of \(D_n\) by \(I_L\) within this
error. Equations \eqref{eq:F} and \eqref{eq:min} allow replacement of
\(I_L\) by \(\int_0^\infty(L-S_t)_+\dd t\) at the same cost.
The remaining discrepancy has integrand \((S_t-L)_+\) before \(t_0\)
and \((L-S_t)_+\) afterwards. In either range it is bounded by
\[
 |S_t-at|\ind\{|S_t-at|\ge|L-at|\}.
\]
By the Poisson cumulants in \eqref{eq:mom},
\(\E(S_t-at)^4=3b^2t^2+24t\zeta(5)\). Up to \(2L\) the expected
integrand is therefore at most
\(C\min(\sqrt L,L^2/|L-at|^3)\), using also the variance.
Integration on the two sides of \(|L-at|=\sqrt L\) gives \(O(L)\).
Beyond \(2L\), use \(L\Prob(S_t\le L)\le Le^{L-t}\).
This proves the claim.

Since \(|\mu_n-\E J|\le\E|D_n-J|\), centering at the respective
means gives
\[
 \left|\chi_n(u/s)-\E e^{\ii u(J-\E J)/s}\right|
 \le \frac{2|u|}{s}\E|D_n-J|\le C|u|L/s .
\]
Each jump of \(S\) of size \(\ell(v)\) at time \(t<t_0\) contributes
\(-(t_0-t)\ell(v)\) to \(J\). In particular,
\(\Var J=b\int_0^{t_0}(t_0-t)^2\dd t=bt_0^3/3=s^2\).
The Poisson exponential formula writes the characteristic function
of \((J-\E J)/s\) at \(u\) as the exponential of
\[
 \int_0^{t_0}\int_0^1
    \bigl(e^{\ii f(t,v)}-1-\ii f(t,v)\bigr)\frac{\dd v}{v}\dd t,
 \qquad f(t,v)=-\frac{u}{s}(t_0-t)\ell(v).
\]
Its quadratic term is \(-u^2bt_0^3/(6s^2)=-u^2/2\). The remainder
is bounded by the integral of \(|f|^3/6\), which is
\(O(|u|^3/\sqrt L)\) by \eqref{eq:mom}. The exponential map is
\(1\)-Lipschitz on the closed left half-plane by integration along a
segment. This gives \eqref{eq:central}.
\end{proof}

\section{Fourier decay on the lattice}\label{sec:decay}

A central approximation does not by itself control Fourier inversion
on the full lattice interval. We obtain the extra decay in two steps.
A conditional Poisson count of small occupied gaps controls the higher
frequencies. At intermediate frequencies we also average over the times
of jumps whose log losses lie in \([1,2]\).

\begin{lemma}\label{lem:decay}
There are constants \(c,C>0\) such that, uniformly for
\(|\theta|\le\pi\) and \(n\) sufficiently large,
\begin{equation}\label{eq:decay}
 |\chi_n(\theta)|\le C\exp\{-c\min(L^3\theta^2,L)\}+CL^{-11}.
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:fixed} gives
\(\Prob(D_n\ne K_L)\le\E|D_n-K_L|=o(L^{-11})\).
Centering does not affect the modulus, so it suffices to estimate
\(\E e^{\ii\theta K_L}\).

\smallskip
\noindent\textit{Removing small losses.}
Fix \(\eta>0\) with \(\eta\kappa<1/8\), and put \(h=\eta L\),
\(\varepsilon=L^{-15}\). Define
\[
 R_t=\sum_{\substack{(r,v)\in\Ncal\\ r\le t\wedge h,\ v<\varepsilon}}
              \ell(v),\qquad S'_t=S_t-R_t .
\]
In every test in \eqref{eq:tests} at \(y=L\), replace \(S_{t-}\) by
\(S'_{t-}\). Retain all the tests, including those at the points
removed from \(S\) and those after \(h\). The new count \(K'\)
dominates \(K_L\). By compensation,
\begin{align}
 \E(K'-K_L)
 &=\int_0^\infty \E\bigl[F(L-S'_t)-F(L-S_t)\bigr]\dd t
       \notag\\
 &\le (h+L+1)\E R_h=O(L^2\varepsilon).
 \label{eq:remove}
\end{align}
Up to time \(h\), use \(F'\le1\) and \(R_t\le R_h\). For \(t>h\),
we have \(S'_t=S'_h+S_t-S_h\ge S_t-S_h\). Thus
\[
 0\le F(L-S'_t)-F(L-S_t)
 \le R_h\min\bigl(1,e^{L-(S_t-S_h)}\bigr).
\]
The increment \(S_t-S_h\) is independent of \(R_h\). By \eqref{eq:min}
the integral of the expected upper bound over \(t>h\) is at most
\((L+1)\E R_h\). Finally
\(\E R_h\le2h\varepsilon\) since \(\ell(v)\le2v\) for \(v\le1/2\).

\smallskip
\noindent\textit{Conditioning on the early large points.}
Condition on the unmarked points \((t_i,v_i)\), \(1\le i\le J_0\),
with \(t_i\le h\) and \(v_i\ge\varepsilon\). Set
\[
 x_i'=\ell(v_i),\qquad X=\sum_{i=1}^{J_0}x_i'=S'_h,\qquad
 G=\{X\le L/4\}.
\]
Since \(X\le S_h\), \eqref{eq:exp} gives
\(\Prob(G^c)\le\exp(-L/8+\kappa h)\).
On \(G\), the threshold in each of the \(J_0\) modified tests is at
least \(\varepsilon e^{3L/4}\). The conditional probability of any
failure is therefore at most \(J_0\exp(-\varepsilon e^{3L/4})\), and
\(\E J_0=h\log(1/\varepsilon)\).

The remaining points before \(h\) do not enter \(S'\). Their accepted
count is conditionally Poisson by independent thinning. Its mean is
\(\int_0^h F(L+\log\varepsilon-S'_t)\dd t\), by rescaling \(v\) in
\eqref{eq:comp}. On \(G\) the argument of \(F\) is at least \(L/2\)
for large \(n\). By \eqref{eq:Flinear} this mean differs by at most
\(he^{-L/2}\) from
\begin{equation}\label{eq:lambda}
 \Lambda=h(L+\log\varepsilon+c_0)-
              \sum_{i=1}^{J_0}x_i'(h-t_i)\ \ge hL/3 .
\end{equation}
For \(r>0\), the modified threshold at \(h+r\) uses the exponent
\[
 L-S'_{(h+r)-}=(L-X)-(S_{(h+r)-}-S_h).
\]
The marked points after \(h\) are independent of all earlier points
and marks. Hence the later count has conditional law \(K_{L-X}\)
and is conditionally independent of both earlier counts. In particular
its conditional law depends on the early points only through \(X\).

Write \(f_\theta(y)=\E e^{\ii\theta K_y}\) and
\(z=e^{\ii\theta}-1=-\beta+\ii\gamma\), where
\(\beta=1-\cos\theta\) and \(\gamma=\sin\theta\). It follows that
\begin{equation}\label{eq:factor}
 f_\theta(L)=\E\!\left[\ind_G e^{\ii\theta J_0}
                 f_\theta(L-X)e^{z\Lambda}\right]+O(L^{-11}).
\end{equation}
Indeed, a mismatch costs at most two in the characteristic function,
so \eqref{eq:remove} and the preceding exceptional probabilities
suffice. Replacing the Poisson mean costs at most \(2he^{-L/2}\)
on \(G\), since \(|z|\le2\) and \(\Re z\le0\).

\smallskip
\noindent\textit{Averaging over the jump times.}
For \(L^{-1/2}\le|\theta|\le\pi\), the bound
\(\beta\ge c\theta^2\) and \eqref{eq:lambda} make the expectation in
\eqref{eq:factor} exponentially small in \(L\). At smaller frequencies
the modulus of the Poisson factor alone can be close to one. For
example, at \(\theta=L^{-5/4}\) we have
\(\beta\Lambda=O(L^{-1/2})\) on \(G\). We keep its phase until we
have integrated over the jump times.

Suppose \(|\theta|\le L^{-1/2}\). Let \(\mathcal A\) be generated by
\(J_0\) and the early large fractions indexed in decreasing order of
size. The Poisson intensity on the early rectangle is a product.
Consequently, given \(\mathcal A\), the variables
\(U_i=(h-t_i)/h\) are independent uniforms on \([0,1]\).
The ordering by size preserves this property, and ties have probability
zero. Write \(\E_U\) for conditional expectation over the times.
In particular \(f_\theta(L-X)\) is \(\mathcal A\)-measurable,
even though the thresholds at earlier points depend on their time
ordering. Once we count all \(J_0\) large points as occupied in
\eqref{eq:factor}, only \(\Lambda\) depends on the jump times.
Since \(G,J_0,X\) are determined by \(\mathcal A\), the modulus of
the expectation in \eqref{eq:factor} is at most
\[
 \E\bigl[\ind_G\bigl|\E_U e^{z\Lambda}\bigr|\bigr].
\]
Here and below the inner integral over the uniform times is evaluated
only for sizes in \(G\), with the product set to zero elsewhere.

Put \(A=h(L+\log\varepsilon+c_0)\), so that
\(\Lambda=A-h\sum_i x_i'U_i\). For each \(i\) define
\[
 a_i=\beta h x_i',\qquad
 \rho_i(u)=\frac{e^{a_i u}}{\int_0^1 e^{a_i v}\dd v}
 \quad(0\le u\le1).
\]
Let \(\psi_i(\xi)=\int_0^1 e^{\ii\xi u}\rho_i(u)\dd u\).
On \(G\), independence gives
\begin{align}
 \E_U e^{z\Lambda}
 &= e^{zA}\prod_{i=1}^{J_0}
    \int_0^1 e^{a_i u-\ii\gamma h x_i'u}\dd u, \notag\\
 \left|\E_U e^{z\Lambda}\right|
 &=\left(\E_U e^{-\beta\Lambda}\right)
      \prod_{i=1}^{J_0}|\psi_i(\gamma h x_i')|. \label{eq:tilt}
\end{align}
The first factor in \eqref{eq:tilt} is at most one because the lower
bound in \eqref{eq:lambda} holds for every choice of times on \(G\).
When \(1\le x_i'\le2\), we have \(0\le a_i\le\eta\) by
\(\beta\le\theta^2/2\) and \(h=\eta L\). Thus \(\rho_i\ge e^{-\eta}\).
Integrating
\(1-\cos(\xi(u-v))\) against two independent copies of this density gives
\[
 1-|\psi_i(\xi)|^2
 \ge e^{-2\eta}\left[1-\left(\frac{\sin(\xi/2)}{\xi/2}\right)^2\right]
 \ge c\min(\xi^2,1).
\]
The ratio at zero is defined by continuity. The last inequality follows
from the expansion at zero, strict positivity of the bracket elsewhere
and its limit at infinity. As \(|\gamma|\ge|\theta|/2\), each such
factor in \eqref{eq:tilt} is at most \(e^{-c r}\) for
\(r=\min(L^2\theta^2,1)\).

Let \(Q\) count the indices with \(1\le x_i'\le2\). All remaining
characteristic functions have modulus at most one. We can now drop
the restriction to \(G\) in the upper bound. Under the original law,
\(Q\) is Poisson with mean \(\lambda_* L\), where
\(\lambda_*=\eta\int_1^2(e^x-1)^{-1}\dd x>0\), since for large \(L\)
all these losses have \(v\ge\varepsilon\). Thus
\begin{align*}
 \E\bigl[\ind_G\bigl|\E_U e^{z\Lambda}\bigr|\bigr]
 &\le \E[\ind_G e^{-crQ}]\le\E e^{-crQ}\\
 &=\exp\{-\lambda_* L(1-e^{-cr})\}
 \le\exp\{-c'\min(L^3\theta^2,L)\}.
\end{align*}
The last step uses \(1-e^{-cr}\ge(1-e^{-c})r\) for \(0\le r\le1\).
In particular, at \(\theta=L^{-5/4}\) the time average yields the
exponent \(c'\sqrt L\). Together with the additive error in
\eqref{eq:factor} and the fixed-size comparison, this proves
\eqref{eq:decay}.
\end{proof}

\section{Fourier inversion and translations of the mean profile}
\label{sec:invert}

Put \(U=\log L\) for the rest of the proof and take \(n\) large enough
that \(U\ge1\). Uniformly for \(n/L^{64}\le m\le n\), we have
\(\log m\sim L\). Consequently Lemma~\ref{lem:decay} implies
\begin{equation}\label{eq:tail}
 \sup_{U<|u|\le\pi s}|\chi_m(u/s)|=O(L^{-10}),
\end{equation}
since \(\min((\log m)^3 u^2/s^2,\log m)\ge cU^2\) in this range.

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Lattice inversion with \(u=s\theta\) gives
\begin{align*}
 s q_n(k)
 &=\frac{1}{2\pi}\int_{-\pi s}^{\pi s}
      e^{-\ii ux_k}\chi_n(u/s)\dd u,\\
 s^2\bigl(q_n(k+1)-q_n(k)\bigr)
 &=\frac{1}{2\pi}\int_{-\pi s}^{\pi s}
      e^{-\ii ux_k}s(e^{-\ii u/s}-1)\chi_n(u/s)\dd u .
\end{align*}
Since \(|s(e^{-\ii u/s}-1)|\le 2s\), the two tails \(U<|u|\le\pi s\)
cost \(O(s^2L^{-10})\) in total by \eqref{eq:tail}. On \([-U,U]\),
\(\bigl|s(e^{-\ii u/s}-1)+\ii u\bigr|\le u^2/(2s)\). Thus replacing
the second multiplier by \(-\ii u\) costs \(O(U^3/s)\) in integral
norm. Lemma~\ref{lem:central} gives
\[
 \int_{-U}^{U}(1+|u|)\left|\chi_n(u/s)-e^{-u^2/2}\right|\dd u
 \le C(U^2+U^5)/\sqrt L .
\]
All errors tend to zero uniformly in \(k\), as the oscillatory factor
has modulus one. Extending the Gaussian integrals to \(\R\) costs
at most a constant times \(\int_U^\infty(1+u)e^{-u^2/2}\dd u=o(1)\).
The first inverse transform is \(\phi(x_k)\). The multiplier
\(-\ii u\) differentiates it in \(x_k\), giving
\(\phi'(x_k)=-g(x_k)\) in the second integral.
\end{proof}

We next compare profiles on the fluctuation scale. Coupling the two
depths before Gaussian approximation supplies a factor proportional to
their displacement in the central-frequency error.

\begin{proposition}\label{prop:translate}
For integers \(n/L^{64}\le m\le n\) and \(0\le d\le LU^2\), let
\[
 \Delta=\Delta(m,d)=d+\frac{L}{a}\log(m/n).
\]
Uniformly over these pairs,
\begin{equation}\label{eq:translate}
 \begin{split}
 &\frac{|d+\mu_m-\mu_n-\Delta|}{L}\\
 &\quad+\sup_k\left|
    \frac{s^2}{L}\bigl(q_m(k-d)-q_n(k)\bigr)
      -\frac{\Delta}{L}g(x_k)\right|
 \le C\frac{U^7}{\sqrt L}.
 \end{split}
\end{equation}
\end{proposition}

\begin{proof}
The first term is at most \(CU/\sqrt L\) by Lemma~\ref{lem:near}.
For the second, Fourier inversion gives
\begin{align*}
 \frac{s^2}{L}\bigl(q_m(k-d)-q_n(k)\bigr)
    &=\frac{s}{2\pi L}\int_{-\pi s}^{\pi s} e^{-\ii u x_k}B(u)\dd u,\\
 B(u)&=\E e^{\ii u(D_m+d-\mu_n)/s}-\chi_n(u/s).
\end{align*}
The first expectation in \(B(u)\) is a phase times \(\chi_m(u/s)\).
By \eqref{eq:tail} the portion with \(|u|>U\) is \(O(s^2L^{-11})\).
Inside \([-U,U]\), use the common sample in Lemma~\ref{lem:near} to get
\[
 \left|B(u)-(e^{\ii u\Delta/s}-1)\chi_n(u/s)\right|
 \le C|u|\sqrt L\,U/s .
\]
Taylor expansion of the phase and \eqref{eq:central} now yield
\[
 \left|B(u)-\frac{\ii u\Delta}{s}e^{-u^2/2}\right|
 \le \frac{C|u|\sqrt L\,U}{s}
       +\frac{u^2\Delta^2}{2s^2}
       +\frac{C|\Delta|(u^2+u^4)}{s\sqrt L}.
\]
Since \(|\Delta|\le CLU^2\), the integrated bound including the factor
\(s/(2\pi L)\) is
\[
 O\left(\frac{U^3}{\sqrt L}+\frac{LU^7}{s}
       +\frac{U^2(U^3+U^5)}{\sqrt L}\right)
 =O(U^7/\sqrt L).
\]
Extending the main integral to \(\R\) costs \(O(U^2 e^{-U^2/2})\).
Here the phase for a shift of the random depth by \(d\) has positive
sign. The resulting main term is
\[
 \frac{\Delta}{2\pi L}\int_{\R}e^{-\ii ux_k}\ii u e^{-u^2/2}\dd u
 =-\frac{\Delta}{L}\phi'(x_k)=\frac{\Delta}{L}g(x_k).
\]
The bounds are independent of \(k\), proving \eqref{eq:translate}.
\end{proof}

\section{From the sampled fragmentation to the profile}\label{sec:cut}

Cut the fragmentation at \(T=8U\). Write \(p_j=p_j(T)\), let \(m_j\)
be the number of the first \(n\) labels on line \(j\), and set
\(r_j=m_j/n\). For each occupied line let \(d_j\) be its visible depth
up to the cut. In sums involving \(r_j\) we omit empty lines. The
displacement suggested by Proposition~\ref{prop:translate} is
\begin{equation}\label{eq:V}
 V_n=\sum_j r_j\left(\frac{d_j}{L}+\frac{1}{a}\log r_j\right).
\end{equation}
We first identify its limit, then control the contribution of the
lines outside the range of the proposition.

\subsection{Depth and entropy up to the cut}

\begin{lemma}\label{lem:V}
We have \(\E|V_n-Z_T|\to0\).
\end{lemma}

\begin{proof}
Denote the count and visible depth on the route of label 1 by \(m(t)\)
and \(d(t)\). Given the fragmentation and this route, put
\(p=e^{-S_t}\). Then \(m(t)\) has conditional law
\(1+\operatorname{Bin}(n-1,p)\). Integrating the binomial generating
function gives the conditional mean of \(n/m(t)\) as
\[
 n\int_0^1(1-p+px)^{n-1}\dd x=\frac{1-(1-p)^n}{p}\le\frac{1}{p}.
\]
Thus conditional Jensen's inequality gives
\begin{equation}\label{eq:logcount}
 \E\log(n/m(t))\le\E S_t=at .
\end{equation}

The depth process counts visible splits at rate \(H_{m(t-)-1}\),
which lies between \(\log m(t-)\) and \(1+\log m(t-)\), also for
\(m(t-)=1\). Its compensated martingale has second moment at \(T\)
bounded by \((1+L)T\). The difference between the rate and \(L\) is
bounded in absolute value by \(1+\log(n/m(t-))\). By
\eqref{eq:logcount},
\begin{equation}\label{eq:early}
 \E\left|\frac{d(T)}{L}-T\right|
 \le\frac{\sqrt{(1+L)T}+T+aT^2/2}{L}=o(1).
\end{equation}
The weighted mean \(\sum_j r_jd_j\) is the sample average of the
depths so far, so by exchangeability the same bound applies to
\(\E|\sum_j r_jd_j/L-T|\).

For the entropy term, define \(D=\sum_j r_j\log(r_j/p_j)\). The
inequality \(\log x\le x-1\) applied to \(p_j/r_j\) shows \(D\ge0\),
even when some lines are empty. With \(p=e^{-S_T}\), averaging over
the tag and using conditional Jensen's inequality gives
\begin{align}
 \E D&=\E\log\frac{m(T)}{np}
 \le\E\log\left(1+\frac{1}{np}\right)
 \le 2n^{-1/2}e^{\kappa T}=o(1).
 \label{eq:relative}
\end{align}
Here we used \(\E[m(T)\mid p]=np+1-p\),
\(\log(1+x)\le2\sqrt{x}\) for \(x\ge0\), and \eqref{eq:exp}.
Conditionally on the fragmentation, \(\sum_j r_j\log p_j\) is an
average of \(n\) independent log masses of mean \(-\Ent_T\). Therefore
\[
 \E\left|\sum_j r_j\log p_j+\Ent_T\right|^2
 \le\frac{\E S_T^2}{n}=\frac{a^2T^2+bT}{n}.
\]
In particular, the entropy comparison includes the contribution of
all unsampled masses through \(\Ent_T\). Since
\(\sum_j r_j\log r_j=D+\sum_j r_j\log p_j\), we obtain
\begin{align*}
 \E|V_n-Z_T|
 &\le \E\left|\sum_j r_jd_j/L-T\right|
    +\frac{1}{a}\E\left|\sum_j r_j\log r_j+\Ent_T\right|\\
 &\le \frac{\sqrt{(1+L)T}+T+aT^2/2}{L}
    +\frac{2e^{\kappa T}+\sqrt{a^2T^2+bT}}{a\sqrt n}.
\end{align*}
Both terms tend to zero for \(T=8\log L\).
\end{proof}

\subsection{Exceptional lines}
Let \(\mathcal B\) consist of the occupied lines for which either
\(m_j<n/L^{64}\) or \(d_j>LU^2\).

\begin{lemma}\label{lem:bad}
As \(n\to\infty\),
\begin{equation}\label{eq:bad}
 \E\sum_{j\in\mathcal B} r_j=O(L^{-12}),
 \qquad \norm{d(T)/L}_2=O(U).
\end{equation}
\end{lemma}

\begin{proof}
The first expectation is the probability that the tagged label is on
an exceptional line. With \(p=e^{-S_T}\), \eqref{eq:exp} gives
\[
 \Prob(p<L^{-48})\le L^{-24}e^{\kappa T}
 =L^{-24+8\kappa}=O(L^{-12}).
\]
Otherwise \(m(T)<n/L^{64}\) entails a deviation of at least \(np/2\)
from its conditional mean for large \(n\). The binomial variance bounds
this conditional probability by \(4/(np)\le4L^{48}/n\).

The tagged chain can be realized by thinning a Poisson clock of rate
\(1+L\) to its current visible rate, choosing the transition at each
acceptance. Hence \(d(T)\) is stochastically dominated by a Poisson
variable of mean \((1+L)T\). This gives the second moment bound and
\[
 \Prob(d(T)>LU^2)\le
   \exp\bigl((e-1)(1+L)T-LU^2\bigr)=o(L^{-12}),
\]
which finishes the proof.
\end{proof}

\subsection{Concentration of the descendant profiles}

Let
\(\mathcal F_T\) be the fragmentation and sampling history up to \(T\),
and denote conditional expectations given \(\mathcal F_T\) by bars.
The independent futures of the occupied lines yield the decompositions
\begin{align*}
 P_n(k)&=\sum_j r_j P_{m_j}^{(j)}(k-d_j),&
 M_n&=\sum_j r_j\bigl(d_j+M_{m_j}^{(j)}\bigr),\\
 \overline P_n(k)&=\sum_j r_j q_{m_j}(k-d_j),&
 \overline M_n&=\sum_j r_j(d_j+\mu_{m_j}).
\end{align*}
Here the pairs indexed by \(j\) in the first row come from conditionally
independent trees of the indicated sizes. This includes singleton
blocks, whose remaining depth is zero.

\begin{lemma}\label{lem:concentration}
At the cut \(T=8\log L\),
\begin{align}
 \E\sup_k |P_n(k)-\overline P_n(k)|
 &\le (n^{-1}+L^{-8})^{1/2}=o(L^{-2}), \label{eq:profileconc}\\
 \E|M_n-\overline M_n|
 &\le C(1+L)^2(n^{-1}+L^{-8})^{1/2}=o(L).
 \label{eq:meanconc}
\end{align}
\end{lemma}

\begin{proof}
For two distinct labels the
probability of occupying the same line is \(\E\sum_j p_j^2=e^{-T}\).
Counting ordered pairs, including the diagonal, gives
\begin{equation}\label{eq:weights}
 \E\sum_j r_j^2=\frac1n+\left(1-\frac1n\right)e^{-T}.
\end{equation}

The sum of the coordinate variances of a random probability mass
function is at most one, since its squared \(\ell^2\)-norm is at most
one. By conditional independence,
\begin{align*}
 \E\sup_k |P_n(k)-\overline P_n(k)|^2
 &\le \E\sum_k |P_n(k)-\overline P_n(k)|^2\\
 &=\E\sum_j r_j^2\sum_k\Var(P_{m_j}^{(j)}(k-d_j)\mid\mathcal F_T)
 \le \E\sum_j r_j^2 .
\end{align*}
Also \(\E M_m^2\le\E D_m^2\) by conditional Jensen's inequality.
Using Lemma~\ref{lem:fixed} we obtain
\[
 \E|M_n-\overline M_n|^2\le C(1+L)^4\,\E\sum_j r_j^2 .
\]
Taking square roots and using \eqref{eq:weights} with \(e^{-T}=L^{-8}\)
proves both bounds. In particular the supremum costs no factor
depending on the number of possible depths.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first compare the conditional means with \(q_n\) and \(\mu_n\).
Since \(\sum_j r_j=1\), subtract these quantities inside the respective
sums. For \(j\notin\mathcal B\) the displacement in
Proposition~\ref{prop:translate} satisfies
\[
 \frac{\Delta(m_j,d_j)}{L}=\frac{d_j}{L}+\frac{1}{a}\log r_j .
\]
These are precisely the summands in \eqref{eq:V} before weighting.
The weighted sum of the errors in \eqref{eq:translate} on these lines is
at most \(CU^7/\sqrt L\). On each exceptional line the left side of
\eqref{eq:translate}, with \(\Delta\) given by the same formula, is
bounded by \(C(L^2+d_j/L)\). Indeed, profile entries are at most one,
\(g\) is bounded, \(|\log r_j|\le L\), and
\(\mu_{m_j}+\mu_n\le C(1+L)^2\) by Lemma~\ref{lem:fixed}. If \(A\)
is the event that the tag lies on an exceptional line, exchangeability
and Lemma~\ref{lem:bad} give
\begin{align*}
 \E\sum_{j\in\mathcal B}r_j(L^2+d_j/L)
 &\le L^2\Prob(A)+\norm{d(T)/L}_2\Prob(A)^{1/2}\\
 &=O(L^{-10}+UL^{-6})=o(1).
\end{align*}
Taking the supremum after summing costs at most the weighted sum of
the individual suprema. Hence
\begin{align*}
 &\E\left|\frac{\overline M_n-\mu_n}{L}-V_n\right|
 +\E\sup_k\left|\frac{s^2}{L}
    \bigl(\overline P_n(k)-q_n(k)\bigr)-V_n g(x_k)\right|\\
 &\hspace{35mm}\le C\bigl(U^7/\sqrt L+L^{-10}+UL^{-6}\bigr)=o(1).
\end{align*}
Since \(s^2/L=bL^2/(3a^3)\), Lemma~\ref{lem:concentration}
allows removal of both bars. This gives
\[
 \E|Y_n-V_n|+
 \E\sup_k\left|\frac{s^2}{L}\bigl(P_n(k)-q_n(k)\bigr)-V_n g(x_k)\right|
 \longrightarrow0.
\]
Lemma~\ref{lem:mart} gives the nonconstant limit \(Z\) and
\(\norm{Z_T-Z}_2\to0\) since \(T\to\infty\). By Lemma~\ref{lem:V},
\(\E|V_n-Z|\le\E|V_n-Z_T|+\norm{Z_T-Z}_2\to0\).
This gives \eqref{eq:mean}, and replacing \(V_n\) by \(Y_n\)
in the supremum costs at most \(\norm{g}_\infty\E|V_n-Y_n|\), proving
\eqref{eq:profile}. Both coordinates of \((R_n,Y_n)\) thus converge
in \(L^1\) on the common space, which implies the claimed joint
convergence in distribution.
\end{proof}

\paragraph{Rate of convergence.}
The same estimates give a quantitative form of Theorem~\ref{thm:main}.
At \(T=8\log L\), equation~\eqref{eq:mtail} gives
\(\norm{Z-Z_T}_2=O(L^{-4})\). The bound in the proof of
Lemma~\ref{lem:V} is \(O(\sqrt{U/L})\), and the two errors
in \eqref{eq:profileconc} and \eqref{eq:meanconc}, after scaling,
are \(O(L^{-2})\) in total. Thus Proposition~\ref{prop:translate} yields
\[
 \E|Y_n-Z|+
 \E\sup_{k\in\Z}\left|
    \frac{s^2}{L}\bigl(P_n(k)-q_n(k)\bigr)-Y_n g(x_k)
 \right|
 =O\left(\frac{(\log L)^7}{\sqrt L}\right).
\]

\bibliographystyle{plain}
\bibliography{refs}

@article{AP,
  author = {Aldous, David and Pittel, Boris},
  title = {The critical beta-splitting random tree {I}: Heights and related results},
  journal = {Ann. Appl. Probab.},
  volume = {35},
  pages = {158--195},
  year = {2025},
  doi = {10.1214/24-AAP2112},
  note = {\href{https://doi.org/10.1214/24-AAP2112}{doi:10.1214/24-AAP2112}}
}

@misc{AJoverview,
  author = {Aldous, David J. and Janson, Svante},
  title = {The critical beta-splitting random tree {II}: Overview and open problems},
  year = {2025},
  howpublished = {\href{https://arxiv.org/abs/2303.02529v3}{{arXiv}:2303.02529v3}}
}

@misc{AJ,
  author = {Aldous, David J. and Janson, Svante},
  title = {The critical beta-splitting random tree {III}: The exchangeable
           partition representation and the fringe tree},
  year = {2024},
  howpublished = {\href{https://arxiv.org/abs/2412.09655}{{arXiv}:2412.09655}}
}

@article{BG,
  author = {Barbour, Andrew D. and Gnedin, Alexander V.},
  title = {Regenerative compositions in the case of slow variation},
  journal = {Stochastic Process. Appl.},
  volume = {116},
  pages = {1012--1047},
  year = {2006},
  doi = {10.1016/j.spa.2005.12.006},
  note = {\href{https://doi.org/10.1016/j.spa.2005.12.006}{doi:10.1016/j.spa.2005.12.006}}
}

@article{Iksanov,
  author = {Iksanov, Alexander},
  title = {The harmonic descent chain and regenerative composition structures},
  journal = {Electron. Commun. Probab.},
  volume = {30},
  year = {2025},
  pages = {1--3},
  doi = {10.1214/25-ECP661},
  note = {\href{https://doi.org/10.1214/25-ECP661}{doi:10.1214/25-ECP661}}
}

@article{INY,
  author = {Iksanov, Alexander and Nikitin, Anatolii and Yakymiv, Roman},
  title = {An infinite balls-in-boxes approach to the critical beta-splitting
           tree: Some central limit theorems},
  journal = {Electron. Commun. Probab.},
  year = {2026},
  volume = {31},
  pages = {1--10},
  doi = {10.1214/26-ECP766},
  note = {\href{https://doi.org/10.1214/26-ECP766}{doi:10.1214/26-ECP766}}
}

@article{KMS,
  author = {Kabluchko, Zakhar and Marynych, Alexander and Sulzbach, Henning},
  title = {General {Edgeworth} expansions with applications to profiles of random trees},
  journal = {Ann. Appl. Probab.},
  volume = {27},
  year = {2017},
  pages = {3478--3524},
  doi = {10.1214/17-AAP1285},
  note = {\href{https://doi.org/10.1214/17-AAP1285}{doi:10.1214/17-AAP1285}}
}

@misc{Schubr,
  author = {Schubr, Scott},
  title = {Limit laws for the {B1}, {B2}, {Rogers}, stairs, cophenetic and
           quartet balance indices of the critical beta-splitting tree},
  howpublished = {Zenodo, edition 7},
  year = {2026},
  doi = {10.5281/zenodo.25646369},
  note = {\href{https://doi.org/10.5281/zenodo.25646369}{doi:10.5281/zenodo.25646369}}
}

@misc{SchubrVar,
  author = {Schubr, Scott},
  title = {Variance asymptotics for leaf height in the critical beta-splitting
           tree, including the constant term},
  howpublished = {Zenodo, edition 4},
  year = {2026},
  doi = {10.5281/zenodo.25644860},
  note = {\href{https://doi.org/10.5281/zenodo.25644860}{doi:10.5281/zenodo.25644860}}
}

@misc{Shmalo,
  author = {Shmalo, Yitzchak},
  title = {Variances and limit laws for the balance indices of the critical
           beta-splitting tree},
  howpublished = {Zenodo},
  year = {2026},
  doi = {10.5281/zenodo.24237789},
  note = {\href{https://doi.org/10.5281/zenodo.24237789}{doi:10.5281/zenodo.24237789}}
}
\end{document}